\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Upper Hessian edges near the ground state of spherical spin glasses with odd interactions},pdfauthor={Yan Ru Pei},pdfkeywords={spherical spin glass, Hessian, ground state, Parisi formula, replica symmetry breaking, overlap synchronization, Langevin dynamics}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\E}{\mathbb E}\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\GS}{\operatorname{GS}}
\newcommand{\Hess}{\nabla_{\rm sp}^2}
\title{\bfseries Upper Hessian edges near the ground state\\of spherical spin glasses with odd interactions}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 22, 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25549428}{doi:10.5281/zenodo.25549428}}
\begin{document}
\maketitle
\begin{abstract}
We study mixed spherical spin glasses without external field whose
interactions may have even and odd degrees. We prove that at every point
with energy close enough to the ground state, the largest eigenvalue of
the spherical Hessian is close to one explicit number $\lambda_+\le0$,
which is given by the minimizer of the zero-temperature Parisi formula.
This holds for all such points at once, with probability exponentially
close to one. For even mixtures it is a theorem of Sellke. With odd
interactions the covariance need not be convex at negative overlaps, and
the remainder in the interpolation bound for two coupled replicas no
longer has an evident sign. We recover the sign
along the path of $2\times2$ overlap matrices used by Sellke, because
the matrix overlaps between replicas are asymptotically positive
semidefinite. As in his proof, a first-order expansion along this path
then gives the value of the edge.
If $\lambda_+<0$, the points of nearly maximal energy lie in separated
wells on which the Hamiltonian is strictly concave. At sufficiently low
temperature, Langevin dynamics started at any sufficiently deep point
stays near it for a time exponential in the dimension.
The theorem applies to an interval of mixtures of degrees 3 and 20 that
have two-step replica symmetry breaking and $\lambda_+<0$.
\end{abstract}

\section{The upper edge and its scope}

The local geometry of high-energy states in a spherical spin glass is
encoded by its spherical Hessian.
Sellke~\cite{Sellke} identifies the limiting largest eigenvalue uniformly
near the ground state for even mixtures.
The scalar ground-state formula and the bulk spectral information used
there are available without this parity assumption.
The obstruction is the sign of the constrained interpolation remainder
when odd interactions are present.
We show that matrix positivity gives that sign along the two-component
path used in~\cite{Sellke}. The initial portion of the path has equal entries, so a
powerwise matrix inequality replaces scalar convexity. The remaining
portion stays close to overlap one, where every scalar tangent
inequality has the desired sign. A first-order expansion of the
resulting two-spin energy bound then excludes an upward Hessian
outlier at any near-ground state.

Let $S_N=\{\sigma\in\R^N:\|\sigma\|^2=N\}$.
The centered Gaussian Hamiltonian has covariance
\[
 \E H_N(\sigma)H_N(\tau)=N\xi(R(\sigma,\tau)),\qquad
 R(\sigma,\tau)=N^{-1}\sigma\cdot\tau,\qquad
 \xi(q)=\sum_{p\ge2}\gamma_p^2q^p\not\equiv0.
\]
Assume that this power series has radius of convergence greater
than one. There is no linear term or external field.
Let $(\zeta,L)$ be the unique minimizer in the scalar
zero-temperature Parisi formula, in the conventions
of~\cite[Proposition~1.1]{Sellke}.
Here $\zeta:[0,1)\to[0,\infty)$ is nondecreasing and right-continuous,
$L>\int_0^1\zeta$, and
\[
 v(q)=L-\int_0^q\zeta(s)\,ds,\qquad
 E_*=\GS(\xi)=\frac12\int_0^1
              \bigl(\xi''(q)v(q)+v(q)^{-1}\bigr)\,dq.
\]
Put $b=v(1)^{-1}$, $d=\sqrt{\xi''(1)}$, and
\begin{equation}\label{eq:edge}
 \lambda_+=2d-b-d^2/b=-\frac{(b-d)^2}{b}\le0.
\end{equation}
The Hessian below is the Riemannian Hessian on the sphere of radius
$\sqrt N$, with eigenvalues in decreasing order.
We use the maximizing convention for the ground-state energy:
$E_*$ is the limit of $N^{-1}\max_{S_N}H_N$.

\begin{theorem}\label{thm:edge}
For every $\tau>0$ there are $\delta,c>0$ and $N_0$ such that,
for all $N\ge N_0$, with probability at least $1-e^{-cN}$,
\[
 \frac{H_N(\sigma)}N\ge E_*-\delta
 \quad\Longrightarrow\quad
 \bigl|\lambda_1(\Hess H_N(\sigma))-\lambda_+\bigr|\le\tau
 \qquad\text{for every }\sigma\in S_N.
\]
\end{theorem}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[
  roadmap/.style={draw=blue!55!black, fill=blue!5, rounded corners=2pt,
    line width=.5pt, align=center, font=\small, inner sep=6pt,
    text width=5.7cm, minimum height=1.15cm},
  cited/.style={roadmap, draw=black!55, fill=gray!8, dashed,
    text width=4.4cm},
  flow/.style={-{Latex[length=2mm]}, draw=black!70, line width=.55pt}
]
\node[cited] (scalar) at (-3.65,0)
  {\textbf{Cited input: scalar Parisi minimizer}\\
   \cite[Propositions~1.1, 1.13,
   Corollary~1.14]{Sellke}};
\node[roadmap] (path) at (2.6,0)
  {\textbf{Selected path and matrix positivity}\\
   Sections~\ref{sec:sign} and~\ref{sec:physical-gg}};
\node[roadmap] (interpolation) at (2.6,-1.85)
  {\textbf{Constrained\\finite-trial interpolation}\\
   Lemma~\ref{lem:finite-trial}};
\node[roadmap] (pair) at (2.6,-3.7)
  {\textbf{Endpoint expansion\\and pair bound}\\
   Section~\ref{sec:endpoint}; Proposition~\ref{prop:pair}};
\node[cited] (bulk) at (-3.65,-5.55)
  {\textbf{Cited input:\\derivative, bulk and\\zero-edge bounds}\\
   \cite[Propositions~1.2, 1.9,
   Corollary~1.10]{Sellke}};
\node[roadmap, line width=.9pt, fill=blue!10] (edge) at (2.6,-5.55)
  {\textbf{Uniform Hessian edge}\\
   Theorem~\ref{thm:edge}; Section~\ref{sec:pair}};
\node[roadmap] (wells) at (2.6,-7.3)
  {\textbf{Strict-edge wells and confinement}\\
   Section~\ref{sec:wells}};
\draw[flow] (path) -- (interpolation);
\draw[flow] (interpolation) -- (pair);
\draw[flow] (scalar.south) |- (pair.west);
\draw[flow] (pair) -- (edge);
\draw[flow] (bulk) -- (edge);
\draw[flow] (edge) -- (wells);
\end{tikzpicture}
\caption{Proof roadmap. Solid blue boxes mark arguments proved here, along the path of~\cite[(2.7)]{Sellke};
gray dashed boxes mark inputs cited from~\cite{Sellke}. Matrix positivity also uses the synchronization theorem
of~\cite{Panchenko,Potts}. The pair bound excludes an upward
Hessian outlier when $\lambda_+<0$; the cited bulk and zero-edge bounds
complete Theorem~\ref{thm:edge}. The final consequences require
$\lambda_+<0$.}\label{fig:proof-roadmap}
\end{figure}

\paragraph{What was known.}
For even mixtures Theorem~\ref{thm:edge} is due to
Sellke~\cite[Theorem~1.3]{Sellke}. His proof requires that there are no
interactions of odd degree $p\ge3$.
Our argument follows his outline. The reduction to two replicas at overlap $1-\varepsilon$, the path~\eqref{eq:path} and
the order parameter $\alpha(t)=\zeta(t/2)/2$ are those of~\cite[Section~2.2, equations~(2.6) and~(2.7)]{Sellke}, and our
first-order expansion corresponds to his Corollary~2.5. Evenness enters his proof through the interpolation bound, which he
takes from a theorem for covariances that are convex on $[-1,1]$. We prove that bound along this path without convexity.
For arbitrary mixtures he proves the lower bound on the largest
eigenvalue and the whole statement in the case $\lambda_+=0$;
see~\cite[Proposition~1.2 and Corollary~1.10]{Sellke}.
We take both from his paper. An earlier version of it also treated the
smallest eigenvalue. That claim is withdrawn in the fourth arXiv
version, and we do not use it.
Xu and Yang~\cite{XY} allow odd interactions. They identify both
edges of the Hessian at the exact global minimum, in probability, for
pure models, for pure-like mixtures under an additional assumption on
the pair complexity, and for one-step mixtures with a strict gap.
Replacing $H_N$ by $-H_N$ turns this into a statement about the maximum.
Their argument is based on the Kac--Rice formula.
Dembo and Subag~\cite{DS} study typical low-temperature Gibbs samples for generic mixtures, which contain odd interactions,
under finite-step symmetry breaking. Sellke~\cite[Section~1.4]{Sellke} notes that their approach gives weaker versions of
his results for such mixtures.

What Theorem~\ref{thm:edge} adds is the case $\lambda_+<0$ with odd
interactions for every mixture, uniformly over all near-ground states.
In particular it covers mixtures beyond one-step replica symmetry
breaking.
For example, combining the published classification of Auffinger and
Zhou~\cite{AZ} with a continuity argument for the endpoint gap yields a
nonempty interval of
$\xi_\lambda(q)=\lambda q^3+(1-\lambda)q^{20}$ that is
two-step and has $\lambda_+<0$.
Although pure-like, this interval does not satisfy Xu--Yang's
Assumption~I, which additionally implies one-step symmetry breaking.
Section~\ref{sec:example} gives this transition-defined example.

The interpolation step is related to recent work on spin glasses with
non-convex covariance. Chen~\cite{Chen} identifies the limiting free
energy of spherical vector spin glasses without assuming convexity.
His formula for the model with a prescribed self-overlap is an infimum
over matrix paths. For covariances whose power series converges
everywhere it therefore also bounds the constrained pressure by the
value along any single path. His paper does not
consider the Hessian. It is a preprint, and we do not use it.
Our bound is proved here only along one path, by Guerra's interpolation.

\paragraph{Plan of the proof.}
We first reduce the theorem to a constrained two-spin energy bound.
The sign inequality in Section~\ref{sec:sign} is the main ingredient.
Section~\ref{sec:interpolation} proves the required finite-trial
interpolation for the exact constrained Haar prior, and
Section~\ref{sec:endpoint} evaluates its low-temperature limit.
Section~\ref{sec:wells} derives the local geometry and confinement
consequences. Figure~\ref{fig:proof-roadmap} summarizes the dependencies.

\section{A constrained pair controls the largest eigenvalue}\label{sec:pair}

For $\varepsilon\in(0,1)$, set
\[
 Q_\varepsilon=
 \begin{pmatrix}1&1-\varepsilon\\1-\varepsilon&1\end{pmatrix},\qquad
 M_N(\varepsilon)=
 \max_{R(\sigma,\tau)=1-\varepsilon}
           \frac{H_N(\sigma)+H_N(\tau)}N.
\]
Let $\mu_{N,Q}$ be normalized Haar measure on
$\{X\in\R^{N\times2}:X^\mathsf TX=NQ\}$.
Write $X_1,X_2$ for its columns and put
\[
 p_N(\beta,Q)=\frac1N\log\int
       e^{\beta(H_N(X_1)+H_N(X_2))}\,d\mu_{N,Q}(X).
\]

\begin{proposition}\label{prop:pair}
If $\lambda_+<0$, there are $\varepsilon_0,C>0$ such that,
for each fixed $0<\varepsilon<\varepsilon_0$,
\[
 \limsup_{\beta\to\infty}\limsup_{N\to\infty}
           \frac{\E p_N(\beta,Q_\varepsilon)}\beta
 \le2E_*+\frac{\lambda_+}{2}\varepsilon+C\varepsilon^2.
\]
For every fixed such $\varepsilon$ and every $\eta>0$,
\[
 \Prob\left(M_N(\varepsilon)>
        2E_*+\frac{\lambda_+}{2}\varepsilon+C\varepsilon^2+\eta\right)
                 \le e^{-cN}
\]
for all sufficiently large $N$, with $c>0$ depending on
$\xi,\varepsilon,\eta$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:edge} from Proposition~\ref{prop:pair}]
Suppose first that $\lambda_+<0$.
For a tangent unit vector $u$ at $\sigma$, choose $\theta$ with
$\cos(2\theta)=1-\varepsilon$ and set
$\sigma_\pm=\cos\theta\,\sigma\pm\sqrt N\sin\theta\,u$.
For all sufficiently large $N$, the global derivative estimates
in~\cite[Proposition~1.9]{Sellke}
give the symmetric geodesic expansion
\[
 \frac{H_N(\sigma_+)+H_N(\sigma_-)}N
 \ge2\frac{H_N(\sigma)}N
       +\frac\varepsilon2\langle u,\Hess H_N(\sigma)u\rangle
       -K\varepsilon^{3/2}
\]
uniformly in $\sigma,u$ on an event of exponentially high probability.
The linear derivative cancels. The expansion follows by applying
one-variable Taylor's theorem to the two unit-speed geodesics and
using $\theta^2=\varepsilon/2+O(\varepsilon^2)$; the uniform
bound on the second derivative absorbs the latter error.
Choose $\varepsilon<\varepsilon_0$, with $\varepsilon_0$ as in Proposition~\ref{prop:pair}, so that
$2C\varepsilon+2K\sqrt\varepsilon\le\tau/2$ and then set
$\eta=\tau\varepsilon/16$ and $\delta=\tau\varepsilon/32$.
On the pair-bound event, the displayed inequality gives, for every
near-ground $\sigma$ and every tangent unit $u$,
\[
 \langle u,\Hess H_N(\sigma)u\rangle
 \le\lambda_++2C\varepsilon+2K\sqrt\varepsilon
                +\frac{2\eta+4\delta}{\varepsilon}
 \le\lambda_++\tau.
\]
Only one fixed $\varepsilon$ is used; no estimate uniform as
$\varepsilon\downarrow0$ is needed.
The all-mixture bulk-edge estimate in
\cite[Proposition~1.2]{Sellke} gives
$\lambda_1(\Hess H_N(\sigma))\ge\lambda_+-\tau$ uniformly
at energy at least $N(E_*-\delta')$, on another event of
exponentially high probability. Replace $\delta$ by
$\min\{\delta,\delta'\}$ and intersect the events.
If $\lambda_+=0$, the upper estimate is already
\cite[Corollary~1.10]{Sellke}, and the same bulk estimate supplies
the lower estimate. This proves the theorem in both cases.
\end{proof}

\section{The sign along a two-component path}\label{sec:sign}

Write
$D_\xi(x,y)=\xi(x)-\xi(y)-\xi'(y)(x-y)$ and
$\mathcal D(A,B)=\sum_{i,j=1}^2D_\xi(A_{ij},B_{ij})$.
Let $\mathcal S$ be the symmetric positive semidefinite matrices
with entries in $[-1,1]$.

\begin{lemma}\label{lem:sign}
For $A\in\mathcal S$ and $y\in[0,1]$,
$\mathcal D(A,y\mathbf1\mathbf1^\mathsf T)\ge0$.
There is $\varepsilon_0>0$ such that
$D_\xi(x,y)\ge0$ for $x\in[-1,1]$ and
$y\in[1-\varepsilon_0,1]$.
\end{lemma}
\begin{proof}
Put $s=\frac14\sum_{ij}A_{ij}\in[0,1]$.
For every integer $p\ge2$, $\sum_{ij}A_{ij}^p\ge4s^p$.
For even $p$ this is Jensen's inequality.
For odd $p$, write $A=\left(\begin{smallmatrix}a&c\\c&b\end{smallmatrix}\right)$.
If $c\ge0$, all entries are nonnegative and the same argument applies.
If $c=-r<0$, positive semidefiniteness gives
$t=(a+b)/2\ge r$; then
$a^p+b^p\ge2t^p$ and
$t^p-r^p\ge(t-r)^p$ give the desired inequality.
Sum over $p$ and apply scalar convexity of $\xi$ on $[0,1]$
between $s$ and $y$ to obtain the first claim.

For the second, scalar convexity already treats $x\ge0$.
For $x\le0$, $\xi'(x)\le\xi'(1)$, and therefore
$D_\xi(x,1)\ge D_\xi(0,1)=\xi'(1)-\xi(1)>0$.
Uniform continuity on the compact negative interval finishes the proof.
\end{proof}

Let
$P_+=\frac12\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$
and
$P_-=\frac12\left(\begin{smallmatrix}1&-1\\-1&1\end{smallmatrix}\right)$.
From now on take $0<\varepsilon<\min\{1,\varepsilon_0\}$, with
$\varepsilon_0$ as in Lemma~\ref{lem:sign}.
Choose the trace-parametrized path
\begin{equation}\label{eq:path}
 \Phi_\varepsilon(t)=
 \begin{cases}
  tP_+,&0\le t\le2-\varepsilon,\\
  (2-\varepsilon)P_++(t-2+\varepsilon)P_-,
                           &2-\varepsilon\le t\le2.
 \end{cases}
\end{equation}
It is positive semidefinite increasing and ends at $Q_\varepsilon$.
On the first segment it has equal entries.
On the last, every entry lies in $[1-\varepsilon,1]$.
Thus Lemma~\ref{lem:sign} applies at every path point.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.15cm,>=Latex]
 \draw[->] (-.1,0)--(4.5,0) node[right] {$P_+$ coefficient};
 \draw[->] (0,-.1)--(0,1.65) node[above] {$P_-$ coefficient};
 \draw[very thick,blue!70!black,->] (0,0)--(3.5,0);
 \draw[very thick,red!70!black,->] (3.5,0)--(3.5,1.1);
 \draw[densely dashed] (0,1.1)--(3.5,1.1);
 \node[left] at (0,1.1) {$\varepsilon$};
 \node[below] at (3.5,0) {$2-\varepsilon$};
 \node[below] at (1.65,-.28) {equal-entry rank-one matrices};
 \node[right,align=left] at (3.57,.53) {entries in\\$[1-\varepsilon,1]$};
 \node[above] at (3.5,1.1) {$Q_\varepsilon$};
 \node[below left] at (0,0) {$0$};
\end{tikzpicture}
\caption{The selected path in $P_+,P_-$ coordinates.
The matrix inequality controls the horizontal segment. The scalar
supporting-line inequality with base point near one controls the
short vertical segment, even for negative cross-overlap entries.
The drawing is schematic.}\label{fig:path}
\end{figure}

\section{The constrained interpolation lemma}\label{sec:interpolation}

We record the precise finite-trial inequality that will be proved by
the arguments below.
Matrix functions $\xi'$ are entrywise, and $\langle A,B\rangle=\tr(A^\mathsf TB)$.
Fix levels $0=Q_0\preceq\cdots\preceq Q_r=Q_\varepsilon$
on \eqref{eq:path}, and masses
$0<m_0<\cdots<m_{r-1}<1$.
Put
\[
 C_k=\beta^2\xi'(Q_k),\qquad
 \Theta_k=\beta^2\sum_{i,j}
       [(Q_k)_{ij}\xi'((Q_k)_{ij})-\xi((Q_k)_{ij})].
\]
For a symmetric multiplier $\Lambda$, let
$\Lambda_r=\Lambda$ and
$\Lambda_k=\Lambda-\sum_{j=k}^{r-1}m_j(C_{j+1}-C_j)$.

\begin{lemma}\label{lem:finite-trial}
If $\Lambda_0\succ0$, then
\begin{align}\label{eq:finite-trial}
 \limsup_N\E p_N(\beta,Q_\varepsilon)
 \le\frac12\bigg\{&
 \langle\Lambda,Q_\varepsilon\rangle-2-\log\det\Lambda
                                      -\log\det Q_\varepsilon\\
 &+\sum_{k=0}^{r-1}\frac1{m_k}
              \log\frac{\det\Lambda_{k+1}}{\det\Lambda_k}
 -\sum_{k=0}^{r-1}m_k(\Theta_{k+1}-\Theta_k)\bigg\}.\nonumber
\end{align}
\end{lemma}

\subsection{The interpolation and its Gaussian fields}

We prove Lemma~\ref{lem:finite-trial} in the following subsections.
For physical pairs $X,X'$, write $R(X,X')=N^{-1}X^{\mathsf T}X'$.
Let $v_\alpha$, $\alpha\in\mathbb N^r$, be the finite Ruelle
probability cascade with masses $m_0,\ldots,m_{r-1}$; its
Poisson construction is recalled below. The number
$\alpha\wedge\alpha'$ is the length of the common prefix, and
equals $r$ when the labels agree. Independently of the cascade,
take Gaussian fields with covariances
\[
 \E Z_i(\alpha)Z_j(\alpha')^{\mathsf T}
       =\mathbf1_{\{i=j\}}C_{\alpha\wedge\alpha'},\qquad
 \E Y(\alpha)Y(\alpha')=\Theta_{\alpha\wedge\alpha'}.
\]
The Schur product theorem gives $C_{k+1}-C_k\succeq0$ and
$\Theta_{k+1}-\Theta_k\ge0$, so independent Gaussian increments
along the tree construct these fields. The explicit powerwise
verification appears in Section~\ref{sec:gaussian-shell}.

Let $V_N^x$ be the physical perturbation defined in
\eqref{eq:physical-perturbation}, independent of all fields just
defined. On the exact orbit $X^{\mathsf T}X=NQ_\varepsilon$, put
\begin{align}
 \mathcal H_{N,t,x}(X,\alpha)
 ={}&\sqrt t\,\beta\bigl(H_N(X_1)+H_N(X_2)\bigr)
   +\sqrt{1-t}\sum_{i=1}^NZ_i(\alpha)\cdot X_{i,\cdot}
                                                    \label{eq:interpolating-field}\\
 &+\sqrt{tN}\,Y(\alpha)+V_N^x(X),\nonumber\\
 Z_{N,t,x}={}&\sum_\alpha v_\alpha\int
             e^{\mathcal H_{N,t,x}(X,\alpha)}\,d\mu_{N,Q_\varepsilon}(X),
 \qquad \phi_N(t,x)=\frac1N\E\log Z_{N,t,x}.\nonumber
\end{align}
The physical perturbation is independent of the cascade label and
will remain the same for every $t\in[0,1]$.

\subsection{Concentration with an exact constrained prior}
\label{sec:rpc-concentration}

We first record a concentration estimate that applies to the Haar prior.
Fix a finite cascade of depth $r$, with masses
$0<m_0<\cdots<m_{r-1}<1$. At each vertex of depth $k<r$, take an
independent Poisson point process of intensity
$m_k u^{-1-m_k}\,du$ on $(0,\infty)$. The unnormalized weight of a
leaf $\alpha\in\mathbb N^r$ is the product $w_\alpha$ of its edge
weights, and $v_\alpha=w_\alpha/T$, where
$T=\sum_\alpha w_\alpha$. The strict inequalities between the masses
ensure $0<T<\infty$ almost surely, as also follows from the moment
argument below.

\begin{lemma}[Concentration for a compact prior]\label{lem:rpc-concentration}
Let $\mu$ be a deterministic probability measure on a compact space
$\Omega$. Consider independent Gaussian fields of the form
\[
 \mathcal H(\sigma,\alpha)
 =G_0(\sigma)+\sum_{k=1}^rG_{\alpha|k}(\sigma),
\]
independent of the cascade weights. Fields attached to distinct vertices
are independent, and their laws depend only on their depths. Assume
continuous sample paths and finite exponential moments of every order
for the supremum of each vertex field. Suppose the common field has a
Gaussian feature representation
$G_0(\sigma)=\langle g,a(\sigma)\rangle$ with
$\sup_\sigma\|a(\sigma)\|^2\le L_N^2$. Then, for
\[
 F_N=\log\sum_\alpha v_\alpha
              \int_\Omega e^{\mathcal H(\sigma,\alpha)}\,d\mu(\sigma),
 \qquad
 v(m)=\frac{\pi^2}{6}(m^{-2}-1),
\]
one has
\begin{equation}\label{eq:rpc-concentration-full}
 \Var F_N\le L_N^2+4v(m_0).
\end{equation}
A bounded deterministic function of $\sigma$ may be added to
$\mathcal H$.
\end{lemma}

\begin{proof}
Condition first on the entire common field $G_0$.
The unnormalized numerator has the form
$S=\sum_i u_i A_i$, where the $u_i$ are the root Poisson points and
the positive marks $A_i$ are independent and identically distributed
given $G_0$, independent of those points. In particular, the spin
integral inside a mark uses only the fixed function $G_0$ and the
Gaussian fields and weights in that mark's own subtree.
The Poisson Laplace functional gives, whenever
$\E[A_i^{m_0}\mid G_0]<\infty$,
\begin{equation}\label{eq:marked-stable-transform}
 \E[e^{-sS}\mid G_0]
 =\exp\left\{-\Gamma(1-m_0)
       \E[A_i^{m_0}\mid G_0]s^{m_0}\right\},\qquad s\ge0.
\end{equation}
Indeed, integrating $1-e^{-suA}$ against
$m_0u^{-1-m_0}\,du$ gives
$\Gamma(1-m_0)s^{m_0}A^{m_0}$.

Here is the required moment induction. At a leaf, bound its spin
integral by the exponential of the suprema of the finitely many
Gaussian fields on its ancestral line. These bounds have moments of
every order. A Poisson sum with exponent $m_k$ and marks with finite
$m_k$th moment has, by \eqref{eq:marked-stable-transform}, all positive
moments of orders below $m_k$. Thus the child sum has the
$m_{k-1}$th moment required at the preceding level, because
$m_{k-1}<m_k$. Multiplication by the exponential supremum of the
independent field at that level preserves this moment. Induction up
the tree proves the root marking condition. The same argument with
all fields zero proves that $T$ is finite and positive.

Let $S_m$ have Laplace transform $\E e^{-sS_m}=e^{-s^m}$.
Its Mellin transform near zero is
\[
 \E S_m^z=\frac{\Gamma(1-z/m)}{\Gamma(1-z)}.
\]
Twice differentiating its logarithm at $z=0$ gives
$\Var(\log S_m)=v(m)$.
Equation \eqref{eq:marked-stable-transform} therefore implies
$\Var(\log S\mid G_0)=v(m_0)$: the conditional marking law affects
only an additive constant in $\log S$.
The denominator has the same log variance. Although $S$ and $T$
share their weights, the triangle inequality in conditional $L^2$
gives
\[
 \Var(F_N\mid G_0)
 =\Var(\log S-\log T\mid G_0)\le4v(m_0).
\]

For each fixed realization of the vertex fields and weights, changing
the common Gaussian feature vector from $g$ to $g'$ changes $F_N$
by at most
\[
 \sup_{\sigma\in\Omega}
       |\langle g-g',a(\sigma)\rangle|
       \le L_N\|g-g'\|.
\]
Its conditional mean over the remaining disorder is consequently
$L_N$-Lipschitz. Gaussian Poincar\'e gives
$\Var\E[F_N\mid G_0]\le L_N^2$.
The law of total variance proves
\eqref{eq:rpc-concentration-full}.
For a separable Gaussian feature space the same inequality follows
by finite Gaussian projection and $L^2$ approximation. The moment
bounds above supply the integrability of the logarithms; for the
analytic mixed-spin field the usual continuous Gaussian
approximation on the compact sphere supplies this passage.
\end{proof}

In the constrained interpolation, $G_0$ contains the physical
Hamiltonian and all physical perturbations. The vertex fields are
linear functions of the spin rows plus scalar Gaussian increments.
Their suprema on the exact orbit have every exponential moment.
At a fixed finite trial, the diagonal covariance of $G_0$ is $O(N)$,
uniformly in interpolation time and in the bounded perturbation
coefficients. Thus \eqref{eq:rpc-concentration-full} gives the
$O(\sqrt N)$ mean absolute fluctuation required in the perturbation
argument. Its constant may depend on $m_0$. Trials with an initial
zero mass are approached after taking $N\to\infty$; this argument
requires no estimate uniform as $m_0\downarrow0$.

\subsection{Physical perturbations and matrix positivity}
\label{sec:physical-gg}

Fix the inverse temperature, the finite cascade trial and the positive
definite self-overlap $Q=Q_\varepsilon$ throughout this subsection.
For physical replicas $X^1,X^2,\ldots$, write
$R_{\ell\ell'}=N^{-1}(X^\ell)^\mathsf T X^{\ell'}$.
The infinite matrix indexed by pairs $(\ell,i)$ is a Gram matrix,
$R_{\ell\ell}=Q$, and every entry lies in $[-1,1]$.
A cross block $R_{\ell\ell'}$ is not initially assumed symmetric.
The expectation $\E$ below averages all Gaussian fields and the cascade
at fixed interpolation time and fixed perturbation coefficients.

\paragraph{Covariance kernels.}
For positive integers $p,m,n_1,\ldots,n_m$ and
$\lambda^1,\ldots,\lambda^m\in(\mathbb Q\cap[-1,1])^2$, set
\begin{equation}\label{eq:gg-kernel}
 \kappa_\theta(A)=4^{-\sum_{j=1}^m n_j}
  \prod_{j=1}^m\bigl((\lambda^j)^\mathsf T
                   A^{\circ p}\lambda^j\bigr)^{n_j}.
\end{equation}
Zero kernels may be omitted. These kernels have absolute value at most
one on the entrywise unit cube. They are positive semidefinite covariance
kernels on the physical configurations. Indeed, if
$R_{\ell\ell'}^{ij}=\langle u_{\ell i},u_{\ell'j}\rangle$, then
\[
 (\lambda^j)^\mathsf T R_{\ell\ell'}^{\circ p}\lambda^j
 =\left\langle\sum_i\lambda_i^j u_{\ell i}^{\otimes p},
                    \sum_i\lambda_i^j u_{\ell'i}^{\otimes p}
   \right\rangle.
\]
Products and positive integer powers preserve this property by tensor
products. In particular signed rational vectors are allowed.

Enumerate the kernels as $\kappa_1,\kappa_2,\ldots$, set $c_j=2^{-j}$,
and take independent centered Gaussian fields $h_{N,j}$ with covariance
\[
 \E h_{N,j}(X)h_{N,j}(X')=N\kappa_j(R(X,X')).
\]
These fields may be realized by finitely many Gaussian polynomial
coefficients for each fixed $N,j$. Choose any integers $J_N\to\infty$,
finite for each $N$, and put
\begin{equation}\label{eq:physical-perturbation}
 V_N^x(X)=\eta_N\sum_{j\le J_N}c_jx_jh_{N,j}(X),
 \qquad \eta_N=N^{-1/16},\qquad x\in[1,2]^{J_N}.
\end{equation}
The same fields and coefficients will be used for all interpolation times.
The perturbation acts on $X$ and does not depend on the cascade label.
Interpolation in its covariance gives, uniformly in $t,x,J_N$,
\begin{equation}\label{eq:gg-pressure-cost}
 0\le\frac1N\bigl(\E\log Z_{N,t,x}-\E\log Z_{N,t,0}\bigr)
 \le 4\eta_N^2\sum_{j\ge1}c_j^2.
\end{equation}
For the lower bound, every covariance kernel has constant diagonal
$\kappa_j(Q)$ and its cross covariance is at most this diagonal.
The upper bound follows from $|\kappa_j|\le1$.

\begin{lemma}[Conditional Ghirlanda--Guerra estimates]
\label{lem:physical-gg}
Let $\langle\cdot\rangle_{N,t,x}$ denote the perturbed Gibbs expectation.
For a bounded measurable function $f$ of the first $n\ge2$ physical
replica overlap blocks, define
\begin{align*}
 \delta_{N,t,x}(f,n,j)=\bigg|
  &\E\langle f\kappa_j(R_{1,n+1})\rangle_{N,t,x}
   -\frac1n\E\langle f\rangle_{N,t,x}
            \E\langle\kappa_j(R_{12})\rangle_{N,t,x}\\
  &-\frac1n\sum_{\ell=2}^n
          \E\langle f\kappa_j(R_{1\ell})\rangle_{N,t,x}
 \bigg|.
\end{align*}
For each fixed $j,n$ and all sufficiently large $N$,
\begin{equation}\label{eq:gg-defect-rate}
 \sup_{0\le t\le1}\E_x\delta_{N,t,x}(f,n,j)
       \le C_{j,n}\|f\|_\infty N^{-3/16},
\end{equation}
where $\E_x$ is uniform coefficient average. The constant can depend
on the fixed inverse temperature, self-overlap and finite trial.
\end{lemma}

\begin{proof}
Fix $j\le J_N$, condition on the other coefficients, and abbreviate
$a=c_j\eta_N$, $h=h_{N,j}$ and $x=x_j$.
Extend this one coefficient to $[0,3]$ and write
$F(x)=\log Z_{N,t,x}$, $\varphi(x)=\E F(x)$.
The concentration estimate \eqref{eq:rpc-concentration-full} gives
\begin{equation}\label{eq:gg-log-concentration}
 \E|F(x)-\varphi(x)|\le C\sqrt N,\qquad 0\le x\le3,
\end{equation}
uniformly in $t$, the other coefficients and $J_N$.
Indeed the root covariance diagonal, including the perturbation, is
$O(N)$, since $\sum_jc_j^2<\infty$.

The first two derivatives and Gaussian integration by parts give
\begin{align}
 F'(x)&=a\langle h\rangle,&
 F''(x)&=a^2\langle(h-\langle h\rangle)^2\rangle,
                                                        \label{eq:gg-derivatives}\\
 \varphi'(x)&=a^2xN\E\langle\kappa_j(Q)-\kappa_j(R_{12})\rangle.
                                                        \label{eq:gg-mean-slope}
\end{align}
In particular $\varphi$ is convex,
$\varphi'(0)=0$, and $0\le\varphi'(x)\le6a^2N$ on $[0,3]$.
Convexity and difference quotients, followed by
\eqref{eq:gg-log-concentration}, imply for $0<y<1$
\begin{equation}\label{eq:gg-convex-estimate}
 \int_1^2\E|F'(x)-\varphi'(x)|\,dx
 \le\frac{4C\sqrt N}{y}
       +2y\bigl(\varphi'(3)-\varphi'(0)\bigr)
 \le\frac{4C\sqrt N}{y}+12a^2Ny.
\end{equation}
For example, the upper difference quotient bounds $F'(x)$ by
$(F(x+y)-F(x))/y$; after subtracting $\varphi'(x)$ its deterministic
error is at most $\varphi'(x+y)-\varphi'(x)$.
The lower quotient gives the other sign, and integrating these errors
gives \eqref{eq:gg-convex-estimate}.

Set $y=N^{-3/16}$. Both terms on the right of
\eqref{eq:gg-convex-estimate} are $O_j(N^{11/16})$.
Dividing by $a$ bounds the integrated fluctuation of $\langle h\rangle$
about $\E\langle h\rangle$ by $O_j(N^{3/4})$.
The thermal fluctuation is smaller: by Cauchy--Schwarz and
\eqref{eq:gg-derivatives},
\begin{align*}
 \int_1^2\E\langle|h-\langle h\rangle|\rangle\,dx
 &\le\left(\int_1^2
       \E\langle(h-\langle h\rangle)^2\rangle\,dx\right)^{1/2}\\
 &=a^{-1}\bigl(\varphi'(2)-\varphi'(1)\bigr)^{1/2}
 \le\sqrt{6N}.
\end{align*}
Consequently
\begin{equation}\label{eq:gg-field-concentration}
 \int_1^2\E\langle|h-\E\langle h\rangle|\rangle\,dx
       \le C_jN^{3/4}.
\end{equation}

Gaussian integration by parts with $n$ replicas yields
\[
 \E\langle fh(X^1)\rangle
 =axN\E\left\langle f\left(
       \kappa_j(Q)+\sum_{\ell=2}^n\kappa_j(R_{1\ell})
                         -n\kappa_j(R_{1,n+1})\right)\right\rangle.
\]
Subtract $\E\langle f\rangle\E\langle h\rangle$ and use the same
identity with one replica. The two self-covariance terms cancel exactly,
because $R_{11}=Q$ is deterministic. We obtain
\[
 \delta_{N,t,x}(f,n,j)
 \le\frac{\|f\|_\infty}{naxN}
       \E\langle|h-\E\langle h\rangle|\rangle.
\]
Now $x\ge1$ and $aN=c_jN^{15/16}$.
Integrating in $x_j$, then in the other coefficients, proves
\eqref{eq:gg-defect-rate}. Every expectation in this calculation was
taken at fixed $t$ and fixed coefficients.
\end{proof}

\paragraph{The structural input and the fixed self-overlap.}
We use the following consequence of matrix synchronization.
It concerns laws of overlap arrays and has no assumption on a product
representation of the finite-volume spin measure.

\begin{lemma}[Matrix positivity from generalized GG identities]
\label{lem:gg-structural}
Let $P$ be a replica-exchangeable law of bounded block Gram arrays
$(R_{\ell\ell'})_{\ell,\ell'\ge1}$ with deterministic self block $Q$.
Suppose that for every kernel \eqref{eq:gg-kernel}, every $n\ge2$ and
every bounded measurable $f$ of the first $n$ overlap blocks,
\begin{equation}\label{eq:exact-matrix-gg}
 P[f\kappa(R_{1,n+1})]
 =\frac1nP[f]P[\kappa(R_{12})]
       +\frac1n\sum_{\ell=2}^nP[f\kappa(R_{1\ell})].
\end{equation}
Then each cross block $R_{\ell\ell'}$ is symmetric positive semidefinite
$P$-almost surely.
\end{lemma}

\begin{proof}
The identity for a constant kernel holds identically.
Polynomial approximation in the contracted entries, continuity in the
rational vectors and a monotone-class argument therefore extend
\eqref{eq:exact-matrix-gg} to the identities in
\cite[Theorem~3, equation~(88)]{Panchenko}.
The resulting structural conclusion is contained in
\cite[Theorem~4]{Panchenko}. We spell out its applicability to our
fixed, possibly non-diagonal self block using the proof in
\cite[Section~6]{Potts}.

For every positive integer $p$ and real vector $\lambda$, the array
$\lambda^\mathsf T R_{\ell\ell'}^{\circ p}\lambda$ is a scalar
exchangeable Gram array. The generalized identities give scalar GG
identities, hence nonnegative cross entries by the scalar positivity
principle used in \cite[Section~6, Lemma~10]{Potts}.
The scalar synchronization statement in that lemma applies jointly
to any finite list of such contractions with the same $p$.
Taking $p=1$ and coordinate vectors therefore makes
$R_{\ell\ell'}^{ii}$ a nondecreasing Lipschitz function of
$q_{\ell\ell'}=\tr R_{\ell\ell'}$.
Taking the vectors $e_i+e_j,e_i-e_j$ shows that
$R_{\ell\ell'}^{ij}+R_{\ell\ell'}^{ji}$ is a Lipschitz function of
$q_{\ell\ell'}$.
Repeating this argument with $p=2$ shows the same for
$(R_{\ell\ell'}^{ij})^2+(R_{\ell\ell'}^{ji})^2$:
the intermediate trace $\sum_i(R_{\ell\ell'}^{ii})^2$ is already a
Lipschitz function of $q_{\ell\ell'}$.
Solving for two numbers from their sum and sum of squares gives
continuous functions $b(q),c(q)$ such that
\[
 \{R_{\ell\ell'}^{ij},R_{\ell\ell'}^{ji}\}
              =\{b(q_{\ell\ell'}),c(q_{\ell\ell'})\}.
\]

It remains to fix their orientation. The trace array is a scalar Gram
array satisfying GG. Its duplication property, as used in
\cite[Section~6, Step~5]{Potts}, implies that for every $q$ in the
support of $q_{12}$ and every $n$, the constant off-diagonal trace
array $q_{\ell\ell'}=q$ lies in the support of the $n$-replica trace
law. Compactness lifts this array to a block Gram array in the support.
For fixed components $i,j$, its distinct-replica blocks are consequently
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \quad\hbox{or}\quad
 \begin{pmatrix}a&c\\b&d\end{pmatrix},
\]
where $a,d,b,c$ depend only on $q$; the diagonal block is the
corresponding principal submatrix of $Q$.
If $b\ne c$, the two orientations define a tournament on the replicas.
For every $m$ and sufficiently large $n$, an elementary tournament
induction supplies two disjoint sets $I_1,I_2$ of size $m$ with all
edges directed from $I_1$ to $I_2$: find a transitive subtournament of
size $2m$ and take its first and last halves.

Represent the block Gram array by vectors $u_\ell,w_\ell$ for
components $i,j$, and let $U_r,W_r$ be their averages over $I_r$.
The common within-component overlaps and the constant diagonal imply
\[
 \|U_1-U_2\|^2=\frac{2(Q_{ii}-a)}m,\qquad
 \|W_1-W_2\|^2=\frac{2(Q_{jj}-d)}m.
\]
Moreover $\langle U_1,W_2\rangle=b$ and
$\langle W_1,U_2\rangle=c$, while
$\|U_r\|\le\sqrt{Q_{ii}}$ and $\|W_r\|\le\sqrt{Q_{jj}}$.
Cauchy--Schwarz thus gives
\[
 |b-c|\le
 \sqrt{\frac{2(Q_{ii}-a)Q_{jj}}m}
 +\sqrt{\frac{2(Q_{jj}-d)Q_{ii}}m}\longrightarrow0.
\]
The entry $Q_{ij}$ does not enter this estimate. This proves symmetry
with our exact non-diagonal self block.
For completeness, positivity also follows directly from the support
arrays after symmetry. For fixed $q$, every off-diagonal block is now
the same symmetric matrix $M(q)$.
Averaging the Gram vectors over all $n$ replicas gives
$[Q+(n-1)M(q)]/n\succeq0$.
Letting $n\to\infty$ yields $M(q)\succeq0$.
Replica exchangeability treats all cross blocks.
\end{proof}

\begin{lemma}[One perturbation for the entire interpolation]
\label{lem:integrated-psd}
There are deterministic coefficient vectors $x_N\in[1,2]^{J_N}$,
independent of the realized disorder and of $t$, such that
\begin{equation}\label{eq:integrated-psd}
 \int_0^1\E\left\langle
             \dist_{\mathrm F}(R_{12},\mathcal S)
             \right\rangle_{N,t,x_N}\,dt\longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal C_Q$ be the compact set of replica-exchangeable laws
on the entrywise bounded block Gram arrays with self block $Q$.
We use the product topology on array entries and weak convergence of
laws. The Gram conditions are closed, since they are determined by
finite principal submatrices.
For each replica number choose a countable uniformly dense family of
polynomials in all oriented entries of its finite overlap array, and
normalize every polynomial to have supremum norm at most one.
Enumerate the absolute GG defects for these tests and
\eqref{eq:gg-kernel}, divided by two, as $D_1(P),D_2(P),\ldots$.
Each defect is a continuous function of $P$, takes values in $[0,1]$,
and includes the product of expectations under this same law.
Thus
\[
 D(P)=\sum_{j\ge1}2^{-j}D_j(P)
\]
is continuous. If $D(P)=0$, uniform approximation and a monotone-class
argument supply every bounded measurable test in
Lemma~\ref{lem:gg-structural}.

Set $\rho(A)=\dist_{\mathrm F}(A,\mathcal S)$ and
$M=\sup_{A\in[-1,1]^{2\times2}}\rho(A)<\infty$.
The function $P\mapsto P[\rho(R_{12})]$ is continuous.
Lemma~\ref{lem:gg-structural} and compactness imply
\[
 \omega(s):=\sup\{P[\rho(R_{12})]:P\in\mathcal C_Q,\ D(P)\le s\}
                  \longrightarrow0\quad(s\downarrow0).
\]
Indeed a sequence violating this assertion would have a convergent
subsequence with zero defect and positive expected distance.

Let $P_{N,t,x}$ be the physical overlap law after averaging Gaussian
and cascade randomness at fixed $(t,x)$.
Lemma~\ref{lem:physical-gg}, followed by dominated convergence for
the summable defects, gives
\[
 d_N:=\E_x\int_0^1D(P_{N,t,x})\,dt\longrightarrow0.
\]
Choose a deterministic $x_N$ with
$\int_0^1D(P_{N,t,x_N})\,dt\le2d_N$; if $d_N=0$, choose from the
full-measure set where the integral vanishes.
For every $s>0$, split the time integral according as the defect is
at most $s$ or greater than $s$ to obtain
\[
 \int_0^1P_{N,t,x_N}[\rho(R_{12})]\,dt
       \le\omega(s)+\frac{2Md_N}{s}.
\]
First let $N\to\infty$, then $s\downarrow0$.
This proves \eqref{eq:integrated-psd} by applying compactness to each
law $P_{N,t,x}$ separately.
\end{proof}

The coefficient vector in Lemma~\ref{lem:integrated-psd} is chosen
from disorder-averaged defects, so it remains deterministic for all
subsequent Gaussian integration by parts. Its pressure cost still
satisfies \eqref{eq:gg-pressure-cost}.
All finite trial parameters remain fixed while $N\to\infty$.
\subsection{The interpolation derivative}

Take the deterministic coefficient vector $x_N$ given by
Lemma~\ref{lem:integrated-psd}. Set
$\Xi(A)=\beta^2\sum_{ij}\xi(A_{ij})$ and fix two replicas
$(X^1,\alpha^1),(X^2,\alpha^2)$.
For $R=R(X^1,X^2)$ and $k=\alpha^1\wedge\alpha^2$, the
$t$ derivative of the covariance of
\eqref{eq:interpolating-field}, divided by $N$, is
\[
 \Xi(R)+\Theta_k-\langle R,C_k\rangle
       =\beta^2\mathcal D(R,Q_k).
\]
At a self pair, $R=Q_\varepsilon=Q_r$ and $k=r$, so this
expression is identically zero. Gaussian integration by parts
therefore gives, for $0<t<1$,
\begin{equation}\label{eq:interpolation-derivative}
 \frac{d}{dt}\phi_N(t,x_N)
 =-\frac{\beta^2}{2}\E\left\langle
          \mathcal D(R_{12},Q_{\alpha^1\wedge\alpha^2})
                          \right\rangle_{N,t,x_N}.
\end{equation}
The perturbation has no covariance derivative, because its
coefficients and fields were fixed before varying $t$.
One can first perform this calculation with finitely many cascade
labels and Gaussian coordinates, then pass to the limit using the
bounded covariance and logarithmic integrability established by
Lemma~\ref{lem:rpc-concentration}.

Every actual cross block belongs to the entrywise unit cube.
Analyticity of $\xi$ gives a constant $K_\xi$ such that
\[
 \mathcal D(A,Q_k)\ge
       -K_\xi\dist_{\mathrm F}(A,\mathcal S)
       \qquad(A\in[-1,1]^{2\times2},\ 0\le k\le r).
\]
Indeed choose a closest matrix in the compact set $\mathcal S$,
apply Lemma~\ref{lem:sign} there, and use a uniform Lipschitz
bound in the first argument. Integrating
\eqref{eq:interpolation-derivative} and using
\eqref{eq:integrated-psd} gives
\[
 \phi_N(1,x_N)\le\phi_N(0,x_N)+o(1).
\]
The derivative is uniformly bounded at fixed trial and $\beta$,
so the endpoint values follow by continuity.

Remove the perturbation at the two endpoints using
\eqref{eq:gg-pressure-cost}. At $t=1$ the unperturbed integrand
factors into its physical-spin and scalar-cascade terms, while at
$t=0$ only the linear Gaussian endpoint remains. Hence
\begin{equation}\label{eq:integrated-comparison}
 \E p_N(\beta,Q_\varepsilon)
 +\frac1N\E\log\sum_\alpha v_\alpha e^{\sqrt N Y(\alpha)}
 \le\mathcal G_N(Q_\varepsilon)+o(1),
\end{equation}
where $\mathcal G_N$ is defined in the next subsection.
This argument only needs positivity of the physical overlap.
It imposes no relation between that overlap and the cascade level.

\subsection{A Gaussian comparison for the normalized Haar endpoint}
\label{sec:gaussian-shell}

Let $Q\succ0$ have diagonal entries one. Write
\[
 \mathcal G_N(Q)=\frac1N\E\log\sum_\alpha v_\alpha
    \int \exp\left\{\sum_{i=1}^N
                        Z_i(\alpha)\cdot X_{i,\cdot}\right\}
                  \,d\mu_{N,Q}(X),
\]
where the row fields have covariance
\[
 \E Z_i(\alpha)Z_j(\alpha')^{\mathsf T}
 =\mathbf1_{\{i=j\}}C_{\alpha\wedge\alpha'},\qquad
 0=C_0\preceq C_1\preceq\cdots\preceq C_r.
\]
They are independent of the cascade weights.
Here $\alpha\wedge\alpha'$ is the length of their common prefix,
with value $r$ when the labels agree.

The trial matrices $C_k=\beta^2\xi'(Q_k)$ have the required
nonnegative increments, including for odd mixtures. Indeed, if
$0\preceq A\preceq B$, then for every integer $\ell\ge1$,
\[
 B^{\circ\ell}-A^{\circ\ell}
 =\sum_{j=0}^{\ell-1}
    A^{\circ j}\circ(B-A)\circ B^{\circ(\ell-1-j)}\succeq0
\]
by the Schur product theorem, with zeroth entrywise powers equal
to the all-ones matrix. Summing with the nonnegative coefficients
of $\xi'$ proves the assertion; convergence is uniform on the
bounded matrix entries in use. The absence of a linear interaction
gives $C_0=\beta^2\xi'(0)=0$.

\begin{lemma}[Exact-Haar Gaussian endpoint]\label{lem:haar-gaussian-full}
For a symmetric matrix $\Lambda$, set
\[
 \Lambda_r=\Lambda,\qquad
 \Lambda_k=\Lambda_{k+1}-m_k(C_{k+1}-C_k),\quad 0\le k<r.
\]
If $\Lambda_0\succ0$, then
\begin{align}\label{eq:haar-endpoint}
 \limsup_{N\to\infty}\mathcal G_N(Q)
 \le\frac12\bigg\{&\langle\Lambda,Q\rangle-2
       -\log\det\Lambda-\log\det Q\nonumber\\
       &+\sum_{k=0}^{r-1}\frac1{m_k}
                      \log\frac{\det\Lambda_{k+1}}{\det\Lambda_k}
                                      \bigg\}.
\end{align}
\end{lemma}

\begin{proof}
We keep the covariance matrices, masses and $Q$ fixed throughout
the $N$ limit.
Let $G$ be an $N\times2$ standard Gaussian matrix, with law $\nu_N$.
Its polar decomposition is
\[
 G=\sqrt N\,US^{1/2},\qquad S=N^{-1}G^{\mathsf T}G,
\]
where $U$ is a uniform orthonormal two-frame, independent of $S$.
For $N\ge3$, the density of $S$ with respect to
$dS_{11}\,dS_{22}\,dS_{12}$ is
\begin{equation}\label{eq:wishart-density-full}
 \frac{N^N}{2^N\Gamma_2(N/2)}
    (\det S)^{(N-3)/2}e^{-N\tr S/2},\qquad
 \Gamma_2(a)=\sqrt\pi\,\Gamma(a)\Gamma(a-\tfrac12).
\end{equation}
The polar independence also shows that
$\sqrt N\,UQ^{1/2}$ has law $\mu_{N,Q}$.

Put $a=\lambda_{\min}(Q)>0$ and fix $0<\delta<a/2$.
Let
\[
 E_\delta=\{S:\|S-Q\|_F\le\delta\},\qquad
 p_{N,\delta}=\Prob(S\in E_\delta).
\]
On this shell, the Sylvester equation
\[
 S-Q=S^{1/2}(S^{1/2}-Q^{1/2})
                    +(S^{1/2}-Q^{1/2})Q^{1/2}
\]
gives
\[
 \|S^{1/2}-Q^{1/2}\|_F
 \le a_\delta:=\frac{\delta}{\sqrt{a-\delta}+\sqrt a}.
\]
Consequently, for $X_S=\sqrt N\,US^{1/2}$ and
$X_Q=\sqrt N\,UQ^{1/2}$,
\[
 \|X_S-X_Q\|_F\le\sqrt N a_\delta,
 \quad \|X_S\|_F\le\sqrt N A_\delta,
 \quad \|X_Q\|_F=\sqrt{2N},\qquad
 A_\delta=\sqrt{2+\sqrt2\delta}.
\]
Writing $K=\max_k\|C_k\|_{\rm op}$, it follows for every pair
of shell configurations and every pair of cascade labels that
the covariances of the linear fields before and after this transport
differ by at most
\begin{equation}\label{eq:shell-covariance-error}
 N D_\delta,\qquad
 D_\delta=K a_\delta(A_\delta+\sqrt2)=O_{Q,K}(\delta).
\end{equation}
To see this, write each covariance as
$\tr(X^{\mathsf T}X'C_k)$, insert and subtract one transported
factor at a time, and use
$|\tr(V^{\mathsf T}WC_k)|
 \le K\|V\|_F\|W\|_F$.

For completeness, the Gaussian pressure comparison uses the
normalized prior consisting of the cascade weights, Haar $U$, and
the conditional distribution of $S$ in $E_\delta$.
For two centered fields with covariance difference $\Delta c$,
interpolation between independent copies gives the derivative
\[
 \frac1{2N}\E\langle
            \Delta c(\rho^1,\rho^1)
                    -\Delta c(\rho^1,\rho^2)\rangle.
\]
Thus a uniform bound $|\Delta c|\le ND_\delta$ bounds the
change in expected pressure by $D_\delta$.
This argument first applies to finite sums of labels. Truncating
the positive numerator and denominator sums, then passing to their
limits, gives the same comparison for the cascade: their logarithms
are integrable by the marking argument in
Lemma~\ref{lem:rpc-concentration}.
For this passage, take increasing truncations containing a fixed
leaf. Its integrable logarithmic contribution bounds the negative
part, and monotone convergence applies after subtracting this
lower bound.
At the transported endpoint the integral over $S$ equals one.
Therefore
\begin{align}\label{eq:haar-shell-comparison}
 \mathcal G_N(Q)\le{}&
 \frac1N\E\log\sum_\alpha v_\alpha
   \int_{N^{-1}G^{\mathsf T}G\in E_\delta}
        e^{\sum_i Z_i(\alpha)\cdot G_{i,\cdot}}\,d\nu_N(G)
        -\frac1N\log p_{N,\delta}+D_\delta.
\end{align}
The covariance estimate is uniform over the labels; a maximum of
the Gaussian fields over all cascade leaves is not used.

On the shell,
\[
 \frac12\sum_iG_{i,\cdot}^{\mathsf T}(\Lambda-I)G_{i,\cdot}
 \le\frac N2\langle\Lambda-I,Q\rangle
                     +\frac{N\delta}{2}\|\Lambda-I\|_F.
\]
Add and subtract this quadratic form in the exponent of
\eqref{eq:haar-shell-comparison}, bound the compensating positive
term by this display, and enlarge the remaining integral to all
Gaussian matrices. This yields
\begin{align}\label{eq:shell-multiplier-full}
 \mathcal G_N(Q)\le{}&
 \frac12\langle\Lambda-I,Q\rangle
 +\mathcal Y_N(\Lambda)
 -\frac1N\log p_{N,\delta}
 +D_\delta+\frac\delta2\|\Lambda-I\|_F,\nonumber\\
 \mathcal Y_N(\Lambda)={}&
 \frac1N\E\log\sum_\alpha v_\alpha\int
  \exp\left\{\sum_i Z_i(\alpha)\cdot G_{i,\cdot}
       -\frac12\sum_iG_{i,\cdot}^{\mathsf T}
                         (\Lambda-I)G_{i,\cdot}\right\}\,d\nu_N(G).
\end{align}
The standard Gaussian density supplies the remaining precision $I$;
hence the precision in the last integral is exactly $\Lambda$.

We next evaluate $\mathcal Y_N$ without requiring any of the
matrices to commute. For $A\succ0$, $D\succeq0$ and $m>0$ with
$A-mD\succ0$, an ordinary Gaussian integral gives
\begin{equation}\label{eq:noncommuting-gaussian-recursion}
 \frac1m\log\E_{z\sim N(0,D)}
       e^{\frac m2(u+z)^{\mathsf T}A^{-1}(u+z)}
 =\frac12u^{\mathsf T}(A-mD)^{-1}u
               +\frac1{2m}\log\frac{\det A}{\det(A-mD)}.
\end{equation}
Indeed, write $z=D^{1/2}g$ and complete the square in $g$.
Its new precision is
$I-mD^{1/2}A^{-1}D^{1/2}\succ0$.
Sylvester's determinant identity gives its determinant
$\det(A-mD)/\det A$, and the Woodbury identity gives
\[
 A^{-1}+mA^{-1}D^{1/2}
 (I-mD^{1/2}A^{-1}D^{1/2})^{-1}D^{1/2}A^{-1}
 =(A-mD)^{-1}.
\]
This proof includes singular $D$, since only its square root is
used and the Gaussian $g$ has identity covariance.

For each site, decompose $Z_i$ into independent tree increments
of covariances $C_{k+1}-C_k$. The Gaussian integral at a leaf has
logarithm
\[
 f_r(z_1,\ldots,z_N)
 =-\frac N2\log\det\Lambda
                    +\frac12\sum_i z_i^{\mathsf T}\Lambda^{-1}z_i.
\]
The finite cascade evaluates its expected normalized logarithm
by the recursion
\[
 f_k(z)=\frac1{m_k}\log\E_{g_{k+1}}
                       e^{m_k f_{k+1}(z+g_{k+1})},
 \qquad 0\le k<r,
\]
where the $N$ row increments in $g_{k+1}$ are independent with
covariance $C_{k+1}-C_k$; the result is $f_0(0)$.
This recursion follows directly from
\eqref{eq:marked-stable-transform}. At the lowest branching level,
the marked sum has a stable law whose scale is the exponential of
the logarithmic moment shown above. Its moment at the preceding
mass is finite, and the same calculation repeats one level higher.
The constants arising from unmarked stable sums are independent
of the Gaussian ancestor values and cancel upon subtracting the
expected log of $T$.

Apply \eqref{eq:noncommuting-gaussian-recursion} with
$A=\Lambda_{k+1}$, $D=C_{k+1}-C_k$ and $m=m_k$.
Independence of the row increments makes the exponential moment
factor over sites at each recursion step. Thus the shared random
cascade weights cause no additional factor, and
\begin{equation}\label{eq:gaussian-cascade-evaluation-full}
 \mathcal Y_N(\Lambda)
 =-\frac12\log\det\Lambda
       +\frac12\sum_{k=0}^{r-1}\frac1{m_k}
                    \log\frac{\det\Lambda_{k+1}}{\det\Lambda_k}.
\end{equation}
All Gaussian integrals are finite since
$\Lambda_k\succeq\Lambda_0\succ0$.
This is also the determinant recursion in
\cite[(2.25)--(2.28), (3.30)]{Ko}.

It remains to keep the normalization of the shell.
Stirling's formula in \eqref{eq:wishart-density-full} gives
\[
 \log\frac{N^N}{2^N\Gamma_2(N/2)}=N+O(\log N).
\]
The density exponent divided by $N$ therefore converges uniformly
on $E_\delta$ to
$\frac12(\log\det S-\tr S+2)$.
Upper and lower bounds on an integral over this fixed
three-dimensional ball give
\[
 \lim_{N\to\infty}\frac1N\log p_{N,\delta}
 =\sup_{S\in E_\delta}
                  \frac12(\log\det S-\tr S+2).
\]
For the lower bound, integrate over a small interior ball near a
maximizer; continuity permits approaching a boundary maximizer
from the interior. Since $\tr Q=2$, continuity now yields
\begin{equation}\label{eq:wishart-entropy-full}
 \lim_{\delta\downarrow0}\lim_{N\to\infty}
                \frac1N\log p_{N,\delta}
                         =\frac12\log\det Q.
\end{equation}
Take $N\to\infty$ and then $\delta\downarrow0$ in
\eqref{eq:shell-multiplier-full}, and substitute
\eqref{eq:gaussian-cascade-evaluation-full} and
\eqref{eq:wishart-entropy-full}.
Because $\langle I,Q\rangle=2$, this proves
\eqref{eq:haar-endpoint}.
\end{proof}

The term $-\frac12\log\det Q$ is fixed by the normalization of
$\mu_{N,Q}$. In particular, with all $C_k=0$ and
$\Lambda=Q^{-1}$, the right side of
\eqref{eq:haar-endpoint} is zero, exactly the pressure of the
zero Hamiltonian. All shell estimates above are made at a fixed
positive-definite $Q$.

\subsection{The scalar cascade term and the finite-trial bound}
\label{sec:finite-trial-completion}

For the scalar cascade field with covariance
$\E Y(\alpha)Y(\alpha')=\Theta_{\alpha\wedge\alpha'}$,
the increments are nonnegative as well: apply the preceding Schur
power identity to
$\sum_{p\ge2}(p-1)\gamma_p^2Q_k^{\circ p}$ and then take
its quadratic form against the all-ones vector.
Since $\Theta_0=0$, independent scalar Gaussian increments
construct this field. The same recursion uses only
\[
 \frac1{m_k}\log\E e^{m_k\sqrt N\,y}
          =\frac{Nm_k}{2}(\Theta_{k+1}-\Theta_k),
 \qquad y\sim N(0,\Theta_{k+1}-\Theta_k).
\]
Consequently its normalized pressure is exactly
\begin{equation}\label{eq:scalar-cascade-full}
 \frac1N\E\log\sum_\alpha v_\alpha e^{\sqrt N Y(\alpha)}
       =\frac12\sum_{k=0}^{r-1}m_k(\Theta_{k+1}-\Theta_k).
\end{equation}
The integrated interpolation inequality, after removal of the
physical perturbation, bounds the constrained physical pressure
by $\mathcal G_N(Q)$ minus
\eqref{eq:scalar-cascade-full}, up to a quantity tending to zero.
Combining this fact with Lemma~\ref{lem:haar-gaussian-full} proves
\eqref{eq:finite-trial}.
In this application $C_k=\beta^2\xi'(Q_k)$ and
$\Theta_k=\beta^2\sum_{ij}[(Q_k)_{ij}\xi'((Q_k)_{ij})
                                      -\xi((Q_k)_{ij})]$;
there is no further factor of $\beta^2$ in
\eqref{eq:scalar-cascade-full}.

The order used here is fixed $Q$, inverse temperature and finite
trial, followed by $N\to\infty$ and shell radius
$\delta\downarrow0$. Trial refinement and the zero-temperature
limit take place subsequently. Thus the shell entropy disappears
after division by $\beta$ at fixed $Q=Q_\varepsilon$; the matrix
$Q_\varepsilon$ is allowed to approach rank one only afterward.

\section{The endpoint expansion}\label{sec:endpoint}

The interpolation bound is used at a specific trial. We first pass
from its finite levels to a continuous path, keeping every level on
the two sign families of Lemma~\ref{lem:sign}.

\begin{lemma}[Continuous selected trial]\label{lem:continuous}
Let $\Phi=\Phi_\varepsilon$, let $\alpha:[0,2]\to[0,\infty)$
be bounded and nondecreasing, and put
$M(t)=\xi''(\Phi(t))\circ\Phi'(t)$ almost everywhere.
For a symmetric $B$ define
$A_B(t)=B-\int_t^2\alpha(s)M(s)\,ds$.
Suppose $A_B(t)\succeq cI$ for every $t$ and some $c>0$.
Then for every $\beta>\|\alpha\|_\infty$,
\[
 \limsup_{N\to\infty}\frac{\E p_N(\beta,Q_\varepsilon)}\beta
 \le\mathcal P_0(B,\alpha,\Phi)
 -\frac{2+2\log\beta+\log\det B+\log\det Q_\varepsilon}{2\beta},
\]
where
\begin{equation}\label{eq:P0}
 \mathcal P_0(B,\alpha,\Phi)=\frac12\left\{
       \int_0^2\langle M,A_B^{-1}\rangle\,dt
       +\langle B,Q_\varepsilon\rangle
       -\int_0^2\alpha\langle M,\Phi\rangle\,dt\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Choose partitions $0=t_0<\cdots<t_r=2$ that contain
$2-\varepsilon$ and whose mesh tends to zero. Choose monotone
step functions $\alpha_h$, constant with value $a_k$ on
$[t_k,t_{k+1})$, converging to $\alpha$ in $L^1$.
Set $Q_k=\Phi(t_k)$, $m_k=a_k/\beta$, and $\Lambda=\beta B$.
At a fixed partition, zero or repeated masses are obtained as limits
of strictly positive, strictly increasing masses in $(0,1)$.
The determinant divided difference in \eqref{eq:finite-trial}
extends continuously at mass zero, and all matrix denominators
remain positive. Apply Lemma~\ref{lem:finite-trial} at strict
masses before taking this finite-dimensional limit.

Since $\xi'(\Phi)'=M$, the finite recursion matrices are
\[
 \Lambda_k=\beta A_h(t_k),\qquad
 A_h(t)=B-\int_t^2\alpha_h(s)M(s)\,ds.
\]
The boundedness of $M$ and $L^1$ convergence imply
$\sup_t\|A_h(t)-A_B(t)\|\to0$, so $A_h\succeq cI/2$
for sufficiently fine approximations. On a step interval,
$A_h'=a_k M$, and thus
\[
 \frac{1}{\beta m_k}
       \log\frac{\det\Lambda_{k+1}}{\det\Lambda_k}
 =\int_{t_k}^{t_{k+1}}\tr(M(t)A_h(t)^{-1})\,dt.
\]
This identity remains valid for $a_k=0$ by continuity.
Also, differentiating $x\xi'(x)-\xi(x)$ entrywise gives
\[
 \frac1\beta\sum_km_k(\Theta_{k+1}-\Theta_k)
   =\int_0^2\alpha_h(t)\langle\Phi(t),M(t)\rangle\,dt.
\]
Dominated convergence treats both integrals. The other terms in
\eqref{eq:finite-trial} give the displayed correction explicitly.
All refinement takes place after the thermodynamic limit at
each fixed finite trial.
\end{proof}

\subsection{The scalar minimizer supplies a positive multiplier}

The strict-edge contact criterion
in the first assertion of~\cite[Corollary~1.14]{Sellke} makes $\zeta$ constant near one;
in particular it is bounded. We use $\alpha(t)=\zeta(t/2)/2$
in Lemma~\ref{lem:continuous}. The next identity produces an
admissible positive multiplier.

\begin{lemma}[Scalar dual identities]\label{lem:scalar}
Define
\[
 G(q)=\xi'(q)-\int_0^qv(s)^{-2}\,ds,\qquad
 A(q)=b-\int_q^1\zeta(s)\xi''(s)\,ds.
\]
Then $A=v^{-1}+\zeta G$, $A(q)\ge L^{-1}>0$, and
\begin{equation}\label{eq:scalar-identities}
 \int_0^1\frac{\xi''}{A}=\int_0^1\frac1v,\qquad
 b-\int_0^1q\zeta\xi''=\int_0^1\xi''v.
\end{equation}
\end{lemma}
\begin{proof}
The scalar optimality conditions in
\cite[Proposition~1.13]{Sellke} state that
$g(q)=\int_q^1G(s)\,ds\ge0$, $G(1)=0$, and
$\operatorname{supp}(d\zeta)\subset\{g=0\}$.
At each interior point of this support, differentiability and
nonnegativity of $g$ give $G=-g'=0$.
At the left endpoint $G(0)=\xi'(0)=0$ uses the absence of a
linear interaction. Hence $G\,d\zeta=0$ as a measure.
Differentiating $v^{-1}+\zeta G$ as a measure gives
$\zeta v^{-2}\,dq+G\,d\zeta+\zeta(\xi''-v^{-2})\,dq
=\zeta\xi''\,dq$.
Its terminal value is $b$, so it equals $A$.
Thus $A(0)=1/L$ and $A'=\zeta\xi''\ge0$, proving
$A\ge1/L>0$.
For the first integral identity use the zero set of $G$, which is
closed and contains both endpoints. Its derivative vanishes almost
everywhere on that set;
hence $\xi''=v^{-2}$ and $A=v^{-1}$ there.
On each complementary interval $\zeta$ is constant, say $z$,
because $d\zeta$ is supported on the zero set of $G$.
If $z>0$, the two integrals over that interval equal respectively
$z^{-1}\log(A_{\rm right}/A_{\rm left})$ and
$z^{-1}\log(v_{\rm left}/v_{\rm right})$.
They agree because $G=0$ at the endpoints.
If $z=0$, $A=1/v$ is constant and the endpoint difference of $G$
gives the same equality without division by $z$.
Summing the nonnegative integrals proves the first identity.
For the second, integration by parts using $A'=\zeta\xi''$
gives $b-\int_0^1q\zeta\xi''=\int_0^1A$.
The identity $G'=\xi''-v^{-2}$ and the endpoint values of $G$ give
$\int_0^1\xi''v=\int_0^1v^{-1}+\int_0^1vG'
=\int_0^1v^{-1}+\int_0^1\zeta G=\int_0^1A$.
\end{proof}

In particular the scalar ground-state formula becomes
\begin{equation}\label{eq:scalar-value}
 \frac12\left\{\int_0^1\frac{\xi''}{A}
              +b-\int_0^1q\zeta\xi''\right\}=E_*.
\end{equation}

\subsection{First-order expansion at the diagonal}

Fix the scalar minimizer throughout; no differentiation of the
minimizer with respect to $\varepsilon$ is required. Write
$M=m_+P_++m_-P_-$ and $q_*=1-\varepsilon/2$.
On $[0,2-\varepsilon]$, direct entrywise multiplication gives
$m_+(t)=\xi''(t/2)$ and $m_-(t)=0$.
On the terminal segment write $s=t-(2-\varepsilon)$. Then
\[
 m_+(t)=\frac{\xi''(q_*+s/2)-\xi''(q_*-s/2)}2,
 \qquad
 m_-(t)=\frac{\xi''(q_*+s/2)+\xi''(q_*-s/2)}2.
\]
Thus $m_+=O(\varepsilon)$ and
$m_-=d^2+O(\varepsilon)$ uniformly there.
Choose
\[
 B_\varepsilon=
 \left(b-\int_{q_*}^1\zeta\xi''
              +\int_{2-\varepsilon}^2\alpha m_+\right)P_+
       +dP_- .
\]
On the first segment $A_{B,+}(t)=A(t/2)$ exactly, while
$A_{B,-}(t)=d+O(\varepsilon)$.
On the last segment the two components are respectively
$b+O(\varepsilon)$ and $d+O(\varepsilon)$.
Lemma~\ref{lem:scalar} therefore gives a positive lower bound
independent of sufficiently small $\varepsilon$.

Choose $\varepsilon$ so small that $[q_*,1]$ lies in the terminal
plateau of $\zeta$, and denote its value by $\zeta_1$.
Taylor's theorem for $\xi''$ gives
\[
 I_\varepsilon:=\int_{q_*}^1\zeta\xi''
       =\frac{\zeta_1d^2}{2}\varepsilon+O(\varepsilon^2),
 \qquad
 D_\varepsilon:=\int_{2-\varepsilon}^2\alpha m_+
       =O(\varepsilon^2).
\]
The first term in twice \eqref{eq:P0} is exactly
\[
 2\int_0^{q_*}\frac{\xi''(q)}{A(q)}\,dq
 +\int_{2-\varepsilon}^2
       \left(\frac{m_+}{A_{B,+}}+\frac{m_-}{A_{B,-}}\right)dt.
\]
Its removed scalar interval contributes
$-\varepsilon d^2/b+O(\varepsilon^2)$, its terminal plus
component is $O(\varepsilon^2)$, and its terminal minus component
is $\varepsilon d+O(\varepsilon^2)$.
For the second term, use
$\langle B,Q_\varepsilon\rangle
=(2-\varepsilon)(b-I_\varepsilon+D_\varepsilon)+\varepsilon d$.
For the last term the initial segment equals
$-2\int_0^{q_*}q\zeta\xi''$; the terminal segment is
$O(\varepsilon^2)$ since its integrand is
$\alpha((2-\varepsilon)m_++s m_-)$.
Consequently
\begin{align*}
 \int\langle M,A_B^{-1}\rangle
   &=2\int_0^1\xi''/A-\varepsilon d^2/b+\varepsilon d+O(\varepsilon^2),\\
 \langle B,Q_\varepsilon\rangle
   &=2b-\varepsilon b-\varepsilon\zeta_1d^2
                                 +\varepsilon d+O(\varepsilon^2),\\
 -\int\alpha\langle M,\Phi\rangle
   &=-2\int_0^1q\zeta\xi''
                                 +\varepsilon\zeta_1d^2+O(\varepsilon^2).
\end{align*}
The two terms containing $\zeta_1d^2\varepsilon$ cancel.
Using \eqref{eq:scalar-value} gives
\begin{equation}\label{eq:expansion}
 \mathcal P_0(B_\varepsilon,\alpha,\Phi_\varepsilon)
   =2E_*+\frac{\lambda_+}{2}\varepsilon+O(\varepsilon^2).
\end{equation}
The error constant depends only on the fixed mixture and minimizer.
Lemma~\ref{lem:continuous}, followed by $\beta\to\infty$ at
fixed $\varepsilon$, proves the expected-pressure assertion of
Proposition~\ref{prop:pair}.

\subsection{From pressure to a uniform pair maximum}

We give the finite-temperature-to-maximum step for the exact
constrained orbit. Write $X=\sqrt N\,UQ_\varepsilon^{1/2}$,
where $U$ is an orthonormal two-frame. For a fixed frame $U_0$,
its Haar neighborhood of Frobenius radius $r$, $0<r<1$, has mass
at least $(r/16)^{2N-3}$. To see this, sample the first column
uniformly on the unit sphere, restrict it to a cap of radius $r/4$,
and rotate its orthogonal complement to that of the first column
of $U_0$. The rotation can be chosen within $r/2$ of the identity.
Restrict the second column in this orthogonal complement to a cap
of radius $r/4$. The spherical-cap bound $(u/4)^{d-1}$ on the
unit sphere in $\R^d$ gives the stated product bound.

On the global derivative event there is a deterministic $K_0$
such that $N^{-1}(H_N(X_1)+H_N(X_2))$ changes by at most
$K_0r$ throughout this neighborhood, uniformly in $U_0$.
Integration over the neighborhood of a maximizing frame gives
\begin{equation}\label{eq:cap}
 M_N(\varepsilon)\le\frac{p_N(\beta,Q_\varepsilon)}\beta
       +K_0r+\frac2\beta\log(16/r).
\end{equation}
The normalized pressure in this display is Gaussian Lipschitz
with squared constant at most
\[
 \frac{2[\xi(1)+\xi(1-\varepsilon)]}{N}.
\]
Indeed its gradient in the Gaussian feature coordinates is a
Gibbs average of the pair-energy feature vector divided by $N$;
each such vector has squared norm equal to the displayed quantity.
Gaussian concentration therefore gives
\[
 \Prob\left(\frac{p_N}{\beta}
                    >\frac{\E p_N}{\beta}+u\right)
 \le\exp\left\{-\frac{Nu^2}
                     {4[\xi(1)+\xi(1-\varepsilon)]}\right\}.
\]
At fixed $\varepsilon,\eta$, first choose $r$ with
$K_0r<\eta/4$, then choose $\beta$ so large that the cap entropy
and the absolute value of the finite-temperature correction in
Lemma~\ref{lem:continuous} together cost less than $\eta/4$.
Finally choose $N$ large enough that the pressure limsup costs
at most another $\eta/4$, and apply concentration with $u=\eta/4$.
Intersecting with the derivative event and using \eqref{eq:cap}
proves the second assertion of Proposition~\ref{prop:pair}.
The order of choices is $\varepsilon,\eta,r,\beta$, finite-trial
and shell accuracies, and finally $N$.

\section{A two-step example with a strictly negative edge}\label{sec:example}

The class in Theorem~\ref{thm:edge} contains odd mixtures outside the
one-step phase.  We prove this using the published phase classification
of Auffinger and Zhou~\cite{AZ}; the endpoint gap requires a further
continuity argument.

\begin{proposition}\label{prop:two-step-example}
For the family
\[
 \xi_\lambda(q)=\lambda q^3+(1-\lambda)q^{20},\qquad 0<\lambda<1,
\]
there exist $a\in(0,1)$ and $e>0$ such that every
$\lambda\in(a,a+e)$ is two-step replica symmetry breaking at zero
 temperature and satisfies
\[
 b_\lambda>\sqrt{\xi_\lambda''(1)},\qquad
 \lambda_+(\xi_\lambda)
 =-\frac{(b_\lambda-\sqrt{\xi_\lambda''(1)})^2}{b_\lambda}<0.
\]
Here the zero-temperature Parisi measure is $d\zeta$, with
$\zeta(0-)=0$. Two-step means that this measure has
exactly two support points in $[0,1)$, one of which is zero.
These mixtures are pure-like in the complexity classification.
\end{proposition}

\subsection{Locating the transition without numerical approximation}

For a mixture normalized by $\xi(1)=1$, put
$A=\xi'(1)$, $B=\xi''(1)$, and
\[
 d_\lambda(z)=1-A\left\{
          \frac{1+z}{z^2}\log(1+z)-\frac1z\right\},\qquad z>0.
\]
The phase function of~\cite[Section~1]{AZ} is
\begin{equation}\label{eq:phase-function}
 \Psi(\lambda)
 =\frac{(B-A)^2}{A^2B}\,d_\lambda(B/A-1)
 =1-\frac2A+\frac B{A^2}-\frac{A-1}{B}-\log(B/A).
\end{equation}
For a $p+s$ mixture, their classification uses
\[
 \Omega=s^2-6(p-1)s+(p-1)(p+7)
\]
and the smaller root $\lambda_1^*$ of
$\xi'(1)\xi'''(1)-2\xi''(1)(\xi''(1)-\xi'(1))=0$.
When $\Omega>0$, Lemma~7(1) of~\cite{AZ} identifies
$\lambda_1^*$ as the local maximum of $\Psi$.
For $(p,s)=(3,20)$, $\Omega=180>0$.
At $\lambda=9/10$, $A=47/10$ and $B=217/5$.  The rational part
of~\eqref{eq:phase-function} equals
\[
 R_0=1-\frac{37}{434}-\frac{20}{47}+\frac{4340}{2209}
       =\frac{2352573}{958706},\qquad
 R_0-\frac73=\frac{346777}{2876118}>0.
\]
Moreover,
\[
 \sum_{j=0}^{7}\frac{(7/3)^j}{j!}-10
       =\frac{55733}{196830}>0.
\]
Thus $B/A=434/47<10<e^{7/3}$, and
$\Psi(9/10)=R_0-\log(B/A)>0$.
The shape conclusion of~\cite[Lemma~7]{AZ}, with its negative values
at the two pure endpoints, gives $\Psi(\lambda_1^*)>0$.

Theorems~3 and~4 of~\cite{AZ} partition the remaining sign condition
on the phase diagram.  Each yields a first transition $a=\lambda_{1\to2}$,
a one-step model at $a$, and a nonempty two-step interval immediately
to its right.  This defines $a$ without needing to select the subsequent
phase transitions.  More explicitly, it is the second coordinate of the
unique transition solution $(x,a)\in(0,1)^2$ of~\cite[Equation~(7)]{AZ}:
\[
 h_\lambda\bigl(0,x,\mathcal W_\lambda(x)/\mathcal L_\lambda(x)\bigr)=0,
 \qquad
 h_\lambda\bigl(x,1,\mathcal L_\lambda(x)\bigr)=0,
\]
where
\begin{align*}
 \mathcal L_\lambda(x)&=\frac{x\xi_\lambda'(1)}{\xi_\lambda'(x)},&
 \mathcal W_\lambda(x)&=
   \frac{x[\xi_\lambda'(1)-\xi_\lambda'(x)]}
        {\xi_\lambda'(x)(1-x)},\\
 h_\lambda(u,v,w)&=\xi_\lambda(v)-\xi_\lambda(u)
              -\xi_\lambda'(u)(v-u)\\
 &\quad +(v-u)[\xi_\lambda'(v)-\xi_\lambda'(u)]
       \left\{\frac1{w-1}-\frac{w\log w}{(w-1)^2}\right\}.
\end{align*}
The braces have their continuous value $-1/2$ at $w=1$.
Writing $\lambda'_{2\to1}$ for the first zero of $\Psi$,
\cite[Lemma~7(2)(b)]{AZ} gives the strict inequality
$a<\lambda'_{2\to1}$.  In particular,
\begin{equation}\label{eq:transition-pure-like}
 \Psi(a)<0.
\end{equation}
The same source defines pure-like mixtures by $\Psi<0$.
Thus, after shortening the two-step interval, all its mixtures are
pure-like.

\subsection{The endpoint is strictly gapped}

The one-step minimizer at $a$ has the form
\[
 v_a(q)=\Delta_a[1+z_a(1-q)],\qquad \Delta_a>0,
\]
where $z_a>0$ is the unique zero of $d_a$ and
\begin{equation}\label{eq:one-step-endpoint}
 \Delta_a^2=\frac1{A_a(1+z_a)}.
\end{equation}
For completeness, define the scalar Parisi functional on admissible $v$ by
\[
 \mathcal Q_\lambda(v)=\frac12\int_0^1
       \bigl(\xi_\lambda''(q)v(q)+v(q)^{-1}\bigr)\,dq.
\]
The formulas follow directly from scalar stationarity. On constant slopes,
\[
 \mathcal Q_\lambda\bigl(\Delta[1+z(1-q)]\bigr)
 =\frac12\left\{\Delta(A+z)
                 +\frac{\log(1+z)}{\Delta z}\right\}.
\]
Stationarity under constant additions to $v$ gives
$A=\int_0^1v(q)^{-2}\,dq=1/[\Delta^2(1+z)]$.
Combining this with stationarity in $\Delta$ gives $d_\lambda(z)=0$.
The replica-symmetric slope $z=0$ cannot minimize when $A>2$:
at $v\equiv A^{-1/2}$, adding a small multiple of $1-q$ has
first variation $(1-A/2)/2<0$.
Finally,
\[
 d_\lambda'(z)=\frac{A}{z^3}\bigl[(z+2)\log(1+z)-2z\bigr]>0.
\]
Indeed, the expression in brackets vanishes at zero and has derivative
$\log(1+z)-z/(1+z)>0$ for $z>0$.
Since $d_\lambda$ increases from $1-A/2$ to $1$, its positive zero
is unique, in agreement with~\cite[Equation~(3)]{AZ}.

By~\eqref{eq:phase-function} and~\eqref{eq:transition-pure-like},
$d_a(B_a/A_a-1)<0$.  Since $d_a$ is strictly increasing,
$z_a>B_a/A_a-1$.  Equation~\eqref{eq:one-step-endpoint} now gives
\begin{equation}\label{eq:gap-at-transition}
 b_a^2=A_a(1+z_a)>B_a.
\end{equation}
To preserve this strict inequality inside the two-step phase, it
suffices to prove continuity of $v_\lambda$ at fixed points below one.
We give the compactness details because weak convergence of the Parisi
measures alone does not give continuity of $v_\lambda(1)$.

\begin{lemma}\label{lem:interior-parisi-continuity}
On every compact interval of coefficients $K\subset(0,1)$, the integrated
minimizers of the $3+20$ family satisfy uniform bounds
$0<c_K\le v_\lambda(q)\le C_K<\infty$ for $q\in[0,1]$.
If $\lambda_n\to\lambda\in K$, then
$v_{\lambda_n}\to v_\lambda$ uniformly on every $[0,q_0]$, $q_0<1$.
\end{lemma}
\begin{proof}
The uniform bounds follow the argument of~\cite[Lemma~2.1]{Sellke}, which treats the family $\xi(t^2q)$.
Choose constants $M,m,B_*>0$ such that, for $\lambda\in K$,
\[
 \mathcal Q_\lambda(v_\lambda)\le M,\qquad
 \xi_\lambda'(1/2)\ge m,\qquad
 \sup_{q\in[0,1]}\xi_\lambda''(q)\le B_*.
\]
The constant trial $v\equiv1$ gives the first bound, and compactness
gives the others.  Nonnegativity of the functional's two integrands,
monotonicity of $v$, and concavity give
\[
 2M\ge\int_0^{1/2}\xi_\lambda''(q)v_\lambda(q)\,dq
       \ge m v_\lambda(1/2),\qquad
 v_\lambda(0)\le2v_\lambda(1/2)\le C:=4M/m.
\]
Choose $0<A_0<\min\{(2M)^{-1},B_*^{-1/2}\}$.
If $v_\lambda(1)\ge A_0$, there is nothing further to prove.
Otherwise $v_\lambda(0)>A_0$, since
$v_\lambda(0)\le A_0$ would imply $\mathcal Q_\lambda(v_\lambda)\ge1/(2A_0)>M$.
Choose $q_*\in(0,1)$ with $v_\lambda(q_*)=A_0$.

Let $\zeta=-v_\lambda'$ and replace its slope after $q_*$ by
$\zeta(q_*-)$.  The resulting admissible concave function $v^*$
agrees with $v_\lambda$ before $q_*$ and satisfies
$v_\lambda\le v^*\le A_0$ after $q_*$.
For $0<x\le A_0$, the function
$x\mapsto\xi_\lambda''(q)x+1/x$ is strictly decreasing.
Minimality therefore forces $v^*=v_\lambda$.
Thus the slope is constant after $q_*$, and the support of $d\zeta$
is contained in $[0,q_*]$.

If the slope vanishes identically, scalar stationarity gives
$v_\lambda(1)=1/\sqrt{\xi_\lambda'(1)}\ge B_*^{-1/2}$.
Otherwise let $r\in[0,q_*]$ be the last support point of $d\zeta$,
including its possible atom at zero.  The scalar contact condition gives
\[
 \xi_\lambda'(1)-\xi_\lambda'(r)
       =\int_r^1v_\lambda(q)^{-2}\,dq
       =\frac{1-r}{v_\lambda(r)v_\lambda(1)}.
\]
Indeed, the contact function in~\cite[Theorem~13]{AZ} has derivative
$-[\xi_\lambda'(q)-\int_0^qv_\lambda^{-2}]$;
at a supported interior minimum this derivative is zero, and at $r=0$
the same identity follows from $\xi_\lambda'(0)=0$.
Since the left side is at most $B_*(1-r)$, we obtain
$v_\lambda(1)\ge1/(B_*C)$.
This proves the uniform bounds with
$c_K=\min\{A_0,(B_*C)^{-1}\}$ and $C_K=C$.

Bounded concave nonincreasing functions are equicontinuous on each
$[0,q_0]$, $q_0<1$; their slopes there have absolute value at most
$C/(1-q_0)$.
Consequently, each sequence has a subsequence converging locally uniformly
on $[0,1)$ to a concave nonincreasing function $v$.
Extend $v$ continuously to one.  The uniform positive bounds make this
an admissible function and dominate both integrands of $\mathcal Q_{\lambda_n}$.
Hence $\mathcal Q_{\lambda_n}(v_{\lambda_n})\to\mathcal Q_\lambda(v)$.
For any fixed admissible $w$, minimality and convergence yield
$\mathcal Q_\lambda(v)\le\mathcal Q_\lambda(w)$.
The scalar functional is strictly convex, so $v=v_\lambda$.
Every subsequential limit is the same, proving the asserted convergence.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:two-step-example}]
By~\eqref{eq:gap-at-transition}, choose $q_0<1$ so close to one that
$v_a(q_0)<B_a^{-1/2}$.
Lemma~\ref{lem:interior-parisi-continuity} and continuity of
$B_\lambda=\xi_\lambda''(1)$ give, for all nearby $\lambda$,
\[
 v_\lambda(1)\le v_\lambda(q_0)<B_\lambda^{-1/2}.
\]
Intersect this neighborhood with the two-step interval to the right
of $a$, and shrink it to retain $\Psi<0$.
This proves all the assertions.
\end{proof}

The two-step interval lies outside the hypotheses of
\cite[Theorems~1.2 and~1.3]{XY}.
Their Assumption~I requires pure-likeness together with a condition on
the pair complexity, and implies zero-temperature one-step symmetry
breaking, as stated immediately before their Theorem~1.2.
Thus pure-likeness of this example is consistent with its additional
scope beyond those results.

\section{Deep wells and local confinement}\label{sec:wells}

The results of this section are consequences of Theorem~\ref{thm:edge}.
For even mixtures the description of the wells is due to
Sellke~\cite[Corollary~1.5]{Sellke}, following an argument of
Ben Arous, Subag and Zeitouni~\cite[Proposition~39]{BSZ} for a class of
pure-like mixtures. Sellke also shows that, for even mixtures with
$\lambda_+<0$ and at low temperature, Langevin dynamics started from the
Gibbs measure keeps a large overlap with its starting point for an
exponentially long time~\cite[Corollary~1.6]{Sellke}, by the argument
of El Alaoui, Montanari and Sellke~\cite[Corollary~2.9]{EMS}.
We give complete proofs that do not need evenness. The dynamical
statement below holds for every sufficiently deep starting point.

We use the realized maximum $\mathfrak M_N=\max_{S_N}H_N$ and write
$\widehat A_\delta=\{H_N\ge \mathfrak M_N-\delta N\}$.
Throughout this section $\lambda_+<0$ and $\kappa=-\lambda_+/2$.
The upper-edge theorem, ground-state concentration, and the global
derivative estimates in~\cite[Proposition~1.9]{Sellke} give constants
$\delta_H,L,c_H>0$ such that, with probability at least $1-Ce^{-c_HN}$,
\begin{align}
 \Hess H_N&\preceq-\kappa I
       &&\text{on }\{H_N/N\ge E_*-\delta_H\},\label{eq:well-input}\\
 \mathfrak M_N/N&\ge E_*-\delta_H/4,\nonumber
\end{align}
and the spherical Hessian has covariant Lipschitz constant $L/\sqrt N$.
Here covariant comparison means comparison after parallel transport
along a minimizing geodesic.

For completeness, this last estimate follows directly from the ambient
derivative bounds
\[
 \|DH_N\|\le B\sqrt N,\qquad
 \|D^2H_N\|_{\rm op}\le B,\qquad
 \|D^3H_N\|_{\rm op}\le B/\sqrt N.
\]
Let $\gamma$ be a unit-speed geodesic and $U,V$
parallel unit tangent fields. Then
\[
 U'=-\frac{\langle U,\gamma'\rangle}{N}\gamma,
 \qquad
 \Hess H_N(U,V)=D^2H_N[U,V]
       -\frac{\langle DH_N,\gamma\rangle}{N}\langle U,V\rangle.
\]
Differentiating the latter expression gives
\begin{align*}
 &D^3H_N[\gamma',U,V]+D^2H_N[U',V]+D^2H_N[U,V']\\
 &\qquad-\frac{D^2H_N[\gamma',\gamma]}N\langle U,V\rangle
       -\frac{\langle DH_N,\gamma'\rangle}N\langle U,V\rangle.
\end{align*}
If the ambient derivative bounds have constant $B$, each term has
absolute value at most $B/\sqrt N$, so one may take $L=5B$.

Set
\[
 r=\min\left\{\frac14,\frac\kappa{2\max\{L,1\}}\right\},\qquad
 \alpha=\kappa/2,\qquad
 \delta_*=
 \min\left\{\frac{\delta_H}4,\frac{\kappa r^2}{256}\right\}.
\]

\begin{proposition}\label{prop:well-geometry}
On the preceding event, simultaneously for every
$0<\delta\le\delta_*$, each connected component $C$ of
$\widehat A_\delta$ contains exactly one critical point $m_C$,
which is a strict local maximum. The component is geodesically convex,
and
\[
 C\subseteq\overline B_g\bigl(m_C,2\sqrt{\delta N/\kappa}\bigr),
 \qquad \operatorname{diam}_g C\le4\sqrt{\delta N/\kappa}.
\]
Moreover $\Hess H_N\preceq-\alpha I$ throughout
$\overline B_g(m_C,r\sqrt N)$.
Distinct components have Euclidean distance at least $(r/4)\sqrt N$.
Every continuous path between distinct components reaches energy at most
$\mathfrak M_N-\kappa r^2N/4$.
\end{proposition}

\begin{proof}
Each connected component is compact. Maximize $H_N$ on $C$, at $m$.
If the gradient at $m$ were nonzero, a short gradient-ascent curve
would remain in the superlevel set and, by connectedness, in $C$,
contradicting maximality. Thus $m$ is critical. Its energy is at least
$N(E_*-\delta_H/2)$, so \eqref{eq:well-input} applies there.
The covariant Lipschitz estimate and $Lr\le\kappa/2$ give
\[
 \Hess H_N\preceq-\alpha I
 \quad\text{on }\overline B_g(m,r\sqrt N).
\]
A spherical ball of angular radius less than $\pi/2$ is geodesically
convex. Integrating the Hessian along the radial geodesic from $m$
therefore yields
\begin{equation}\label{eq:well-radial}
 H_N(y)\le H_N(m)-\frac\kappa4d_g(m,y)^2
 \qquad(d_g(m,y)\le r\sqrt N).
\end{equation}
At the boundary this is below $\mathfrak M_N-\delta N$, so
$\widehat A_\delta$ misses that boundary.

The set $V=\widehat A_\delta\cap B_g(m,r\sqrt N)$ consequently
equals the intersection with the closed ball. It is relatively open
and relatively closed in $\widehat A_\delta$.
Strong geodesic concavity makes $V$ geodesically convex, hence connected.
Since $m\in V\cap C$, connectedness gives both $V\subseteq C$ and
$C\subseteq V$; thus $C=V$.
This argument does not assume that a connected component is path connected
before proving its convexity.
Equation~\eqref{eq:well-radial} implies the radius bound, which by
the choice of $\delta_*$ is at most $r\sqrt N/8$.

There is no second critical point in the concave ball: along the radial
geodesic to such a point at distance $\rho>0$, the terminal directional
derivative would be at most $-\alpha\rho<0$.
The same observation shows that distinct component maxima have
geodesic distance at least $r\sqrt N$ and hence Euclidean distance at
least $2\sin(r/2)\sqrt N\ge(r/2)\sqrt N$.
Subtracting the two component radii gives separation $(r/4)\sqrt N$.
Any path to another component must leave the first maximum's
$r\sqrt N$-ball; equation~\eqref{eq:well-radial} at its boundary
gives the claimed energy barrier.
All constants were chosen independently of $\delta$, proving simultaneity.
The proof includes singleton components at the threshold.
\end{proof}

Consider Langevin dynamics with generator
\[
 \mathcal L_\beta=\Delta_{\rm sp}
       +\beta\langle\nabla_{\rm sp}H_N,\nabla_{\rm sp}\,\cdot\,\rangle.
\]
This convention has tangent Brownian noise coefficient $\sqrt2$.

\begin{lemma}\label{lem:radial-confinement}
Let $N\ge2$, $\alpha,\beta>0$, and $H\in C^2(S_N)$.
Suppose $m$ is critical and $\Hess H\preceq-\alpha I$ on
$\overline B_g(m,R\sqrt N)$, where $0<R\le1/4$.
Let $\tau=\inf\{t:d_g(m,X_t)\ge R\sqrt N\}$ and put
$a=\beta\alpha/4$. If $d_g(m,x)\le R\sqrt N/4$, then
\begin{equation}\label{eq:radial-exit}
 \Prob_x(\tau\le T)
 \le e^{-15aR^2N/16}+2aNT e^{-(aR^2-1/2)N}
 \qquad(T\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Write $\rho=d_g(m,\cdot)$ and $u=\rho^2$.
Squared distance is smooth on a neighborhood of the closed ball,
including at $m$, since the antipode is excluded. The radial formulas are
\[
 |\nabla u|^2=4u,\qquad
 \Delta u=2+2(N-2)\frac\rho{\sqrt N}\cot\frac\rho{\sqrt N}
          \le2(N-1).
\]
At the center they hold by continuous extension, also for $N=2$.
Radial integration of the Hessian gives
$\langle\nabla H,\nabla\rho\rangle\le-\alpha\rho$, and hence
$\mathcal L_\beta u\le2(N-1)-2\beta\alpha u$.
For $F=e^{au}$, the diffusion chain rule gives
\[
 \frac{\mathcal L_\beta F}{F}
 \le2aN+(-2a\beta\alpha+4a^2)u
 =2aN-a\beta\alpha u.
\]
Where the right side is positive, $au<N/2$; elsewhere
$\mathcal L_\beta F\le0$. Thus $\mathcal L_\beta F\le2aNe^{N/2}$
throughout the ball.
Extend $F$ smoothly and positively to the compact sphere, agreeing
on a neighborhood of the closed ball. Stopped Dynkin's formula gives
\[
 \E_x F(X_{T\wedge\tau})\le F(x)+2aNTe^{N/2}.
\]
All coefficients and the extended test function are bounded for each
fixed $N,\beta$, so this stopping step has no integrability issue.
On $\{\tau\le T\}$, continuity gives $F(X_\tau)=e^{aR^2N}$;
the initial value is at most $e^{aR^2N/16}$.
Dividing by the boundary value proves~\eqref{eq:radial-exit}.
\end{proof}

\begin{corollary}\label{cor:deep-confinement}
For every $\eta>0$ there are $\delta_\eta,\beta_0,c>0$ and $N_0$
such that, for every $N\ge N_0$, with disorder probability at least
$1-e^{-cN}$,
\[
 \sup_{\beta\ge\beta_0}\ \sup_{x\in\widehat A_{\delta_\eta}}
 \Prob_x^{\beta,H_N}\left(
   \inf_{0\le t\le e^{cN}}R(x,X_t)<1-\eta\right)\le e^{-cN}.
\]
Both the starting point and the inverse temperature may be chosen
after observing the disorder.
\end{corollary}

\begin{proof}
Take $R=\min\{r,\sqrt\eta\}$ and
$\delta_\eta=\min\{\delta_*,\kappa R^2/64\}$.
Proposition~\ref{prop:well-geometry} places every permitted start within
$R\sqrt N/4$ of its component maximum. Take
$\beta_0=4/(\alpha R^2)$, so $aR^2\ge1$.
For $N\ge1$, the function $a\mapsto a e^{-aR^2N}$ decreases on
$a\ge1/R^2$. Lemma~\ref{lem:radial-confinement}, with $T=e^{N/8}$,
is therefore bounded uniformly for all $\beta\ge\beta_0$ by
\[
 e^{-15N/16}+\frac{2N}{R^2}e^{-3N/8}\le e^{-N/4}
\]
for sufficiently large $N$, with threshold independent of $\beta$.
Before exiting, $d_g(x,X_t)\le5R\sqrt N/4$, whence
\[
 1-R(x,X_t)=\frac{|x-X_t|^2}{2N}
 \le\frac{d_g(x,X_t)^2}{2N}\le\frac{25R^2}{32}<\eta.
\]
The same deterministic estimate holds for every component and start,
so no union bound over components is needed.
Decrease $c$ below both $1/8$ and the disorder-event exponent,
and enlarge $N_0$ to absorb its fixed prefactor.
\end{proof}

The corollary proves local confinement. A global mixing lower bound
would require additional information about the Gibbs masses of
different wells; it does not follow from this statement alone.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry
out separate informal checks of the arguments and draft the manuscript.
These checks do not constitute peer review or formal verification.

\end{document}